\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Blue percolation in dimension six by sequential forcing},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, blue percolation, dependent percolation, second moment, Ising model}}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\title{\bfseries Blue percolation in dimension six\\by sequential forcing}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[3pt]\small\href{https://doi.org/10.5281/zenodo.25480702}{https://doi.org/10.5281/zenodo.25480702}}
\begin{document}
\maketitle
\begin{abstract}
For the nearest-neighbor Edwards--Anderson model on $\mathbb Z^6$ with
independent fair unit signs, zero field and $\tanh\beta=9/50$, we prove that
both overlap signs contain infinite Chayes--Machta--Redner blue clusters
almost surely in every periodic joint limit. The two unions of infinite
clusters have equal positive density, the spatial overlap vanishes and the
spin-glass susceptibility is less than $9/4$. The proof compares the blue
exploration to percolation on the plus sites of a ferromagnetic Ising model
with independent bond thinning. We reveal the auxiliary spins in a common
order and normalize each path by the successive conditional probabilities
of its required spins. Disjoint paths then have mixed second moment exactly
one. For intersecting paths a likelihood estimate on the common sites
reduces the second moment to a finite matrix involving a five-dimensional
difference walk. The local comparison and the matrix bound use
computer-assisted arithmetic checks.
\end{abstract}

\section{Blue clusters and overlap signs}\label{main:intro}

Two samples drawn independently at fixed couplings divide the
lattice into sites where they agree and sites where they disagree. A blue
bond can join two sites only within one of these sets. We prove that in
dimension six both sets carry infinite blue clusters at a temperature where
the fractions of sites in those clusters are exactly balanced.

On the nearest-neighbor torus $\mathbb T_L^6=(\mathbb Z/L\mathbb Z)^6$ let
the edge couplings $J_e$ be independent and uniform on $\{-1,1\}$.
Given $J$, draw $\sigma,\tau$ independently from the zero-field law
\[
 \mu_{L,J,\beta}(\sigma)=Z_{L,J,\beta}^{-1}
  \exp\!\left(\beta\sum_{e=xy}J_e\sigma_x\sigma_y\right),
 \qquad \sigma\in\{-1,1\}^{\mathbb T_L^6}.
\]
Write $q_x=\sigma_x\tau_x$ and use $+$ and $-$ for the two values of a
sign. The blue marginal of the Chayes--Machta--Redner (CMR)
representation \cite{bluepaperCMR}, in the spin-glass formulation
of \cite[Sec.~II.B, (10) and (12)]{bluepaperMNS}, has conditionally
independent indicators $B_e$ with
\begin{equation}\label{main:blue}
 \Pp(B_{xy}=1\mid J,\sigma,\tau)
 =(1-e^{-4\beta})\ind\{J_{xy}\sigma_x\sigma_y=J_{xy}\tau_x\tau_y=1\}.
\end{equation}
In particular $B_{xy}=1$ implies $q_x=q_y$. Write $\nu_L$ for the joint
law of $J,\sigma,\tau,B$. Both factors of $Z_{L,J,\beta}^{-1}$ enter
before averaging over $J$. A \emph{periodic joint limit} is any local
weak limit $\nu$ of these laws along a subsequence $L\to\infty$.
Such limits exist by compactness and are translation invariant.
Write $C_{\mathrm b}(x)$ for the blue component of $x$ and $o$ for the
origin.

\begin{theorem}\label{main:theorem}
Let $\tanh\beta=9/50$. There is a $\theta>0$ such that for every
periodic joint limit $\nu$,
\[
 \nu\big(q_o=s,\ |C_{\mathrm b}(o)|=\infty\big)\ge\theta
 \qquad (s=\pm1).
\]
With $\nu$-probability one there is an infinite blue component of each
sign in the same configuration.
\end{theorem}

The almost sure assertion also holds after conditioning on the couplings
for almost every disorder sample under each such limit. The rooted bound
is averaged over the disorder. We make no assertion about arbitrary
selections of infinite-volume Gibbs states or the number of infinite
components of either sign.

For $\Lambda_m=[-m,m]^6\cap\mathbb Z^6$, write
\[
 Q=\lim_{m\to\infty}\frac1{|\Lambda_m|}\sum_{x\in\Lambda_m}q_x,\qquad
 D_s=\lim_{m\to\infty}\frac1{|\Lambda_m|}\sum_{x\in\Lambda_m}
 \ind\{q_x=s,\ |C_{\mathrm b}(x)|=\infty\}.
\]
These limits exist almost surely by the pointwise ergodic theorem.
The denominator in $D_s$ counts \emph{all} sites. The numerator includes
every infinite blue component of sign $s$.

\begin{corollary}\label{main:balance}
Under the hypotheses of Theorem~\ref{main:theorem},
\[
 \chi_{\mathrm{SG}}(\nu)=\sum_{x\in\mathbb Z^6}\E_\nu[q_oq_x]<9/4,
 \qquad Q=0,\qquad D_+=D_->0\quad\text{almost surely}.
\]
\end{corollary}
\begin{proof}
For symmetric iid couplings in zero field let $x=\E\cosh(2\beta J_e)$.
The susceptibility bound of \cite[Proposition~5.1]{peiBlue} applies at
degree $\Delta=12$ if $x^{\Delta-1}<3$. It bounds the susceptibility
by $\chi_*=1+(x^\Delta-1)/(3-x^{\Delta-1})$ and the mean square of the
overlap average in a finite box $\Lambda$ by $\chi_*/|\Lambda|$.
Here, with $t=\tanh\beta$,
\[
 x=\frac{1+t^2}{1-t^2}=\frac{2581}{2419}<1.067,\qquad
 x^2<1.139,\quad x^4<1.298,\quad x^8<1.685.
\]
Thus $x^{11}<1.685\cdot1.139\cdot1.067<2.05$ and
\[
 \chi_*<1+\frac{2.05\cdot1.067-1}{3-2.05}<\frac94.
\]
It follows that $\E_\nu Q^2=0$. By \cite[Corollary~6.4]{peiBlue},
a positive probability of $D_+\ne D_-$ in this periodic ensemble would
imply $\E_\nu Q^2>0$. This gives equality of the densities without any
assumption on how finite blue clusters contribute to the overlap.

If $\{D_s=0\}$ had positive probability, conditioning on this invariant
event would preserve stationarity. Bounded convergence would identify
the conditional probability that a given site belongs to an infinite blue
component of sign $s$ with the conditional mean density, zero.
Taking a countable union over sites contradicts Theorem~\ref{main:theorem}.
\end{proof}

Percolation at this point therefore gives no spin-glass order through
a density imbalance. The corollary assigns no density to an individual
infinite component.

\subsection{Why change the path weights?}

Theorem~1.2 and Table~1 of \cite{peiBlue} give explicit points with
percolation of both signs in dimensions seven through twelve. In the
lower dimensions of that range, paths alternate short lateral walks in
three coordinates with positive steps in the remaining coordinates.
The second moment there pays for correlations even between disjoint
paths. Controlling the resulting sum uses transience of the difference
of the forward positions \cite[Theorem~4.12]{peiBlue}. With only three
forward coordinates this difference is a recurrent walk on a plane.

We retain the paths and change the normalization. In the auxiliary
ferromagnet, imagine forcing all spins along a path to be plus as they
are revealed. The density of that procedure has mean one and is supported
on a plus path. With a common reveal order, the product of the densities
for two disjoint paths is exactly the density for their union.
Only intersections cost anything in the second moment. We can now use
the full difference walk, with three lateral coordinates and a
two-dimensional forward displacement. Its Green function is finite.
For the remaining cost we
compare forcing with conditioning on the common sites and average over
a random choice of the common order. A shared edge improves this estimate
because adjacent spins in the ferromagnet favor agreement.

We first give the transfer to the spin glass so that the precise
requirements on this second moment are clear. Sections~\ref{sec:local}
and~\ref{sec:arith} give the local spin and bond comparisons and the
finite arithmetic checks. All terminating decimals below denote exact
rationals.

\section{From an auxiliary crossing to coexistence}\label{main:bridge}

Fix
\begin{equation}\label{main:parameters}
 p=\frac{3179}{10000},\qquad
 e^{2K}=\frac{1057439}{10^6},\qquad
 e^{2h}=\frac{169091}{200000},\qquad
 r=.428,\qquad r_c=.444.
\end{equation}
The auxiliary law $\Pp^{\mathrm{aux}}_L$ consists of spins $X$ with law
\[
 \mu_L(X)\ \propto\
 \exp\!\left(K\sum_{xy}X_xX_y+h\sum_x X_x\right)
\]
on the same torus and, independently, iid Bernoulli$(p)$ bonds $Y$.
Here $K>0$ and $h<0$. We will use $\alpha=\tanh K$, for which
$12\alpha<1$. The constants $r,r_c$ enter only the second moment.

Write $B_n$ for the graph-distance ball about $o$ of radius $n$ and
$\partial B_n$ for its outermost layer. Let $O_n$ be the event that a
path in $B_n$ joins $o$ to $\partial B_n$ using only $X=+$ sites
and $Y=1$ edges, including the requirement $X_o=+$. Write $O_n^s$
for the event that $q_o=s$ and a blue path in $B_n$ joins $o$ to
$\partial B_n$.
Every site of such a blue path has sign $s$.

For a vertex $v$ with neighbor set $N(v)$, put
\[
 \mathcal E_v=\sigma\big(q_x:x\ne v,\ B_e:e\not\ni v\big),\qquad
 \mathcal E_v^+=\mathcal E_v\vee\sigma(q_v),\qquad
 D_F=\bigcap_{w\in F}\{B_{vw}=0\}\quad(F\subseteq N(v)).
\]
We use two local inequalities, proved in Section~\ref{sec:local} with
the arithmetic checks in Section~\ref{local:checks}. For every $L\ge4$,
\begin{equation}\label{main:site}
 \nu_L(q_v=+\mid\mathcal E_v)\ge
 \gamma_v(q):=\frac{1}{1+\exp(-2h-2K\sum_{w\sim v}q_w)}
 \quad\text{almost surely}.
\end{equation}
For $u\sim v$, $F\subseteq N(v)\setminus\{u\}$ and every
$H\in\mathcal E_v^+$ contained in $\{q_u=q_v=+\}$,
\begin{equation}\label{main:bond}
 \E_{\nu_L}[\ind_H\ind_{D_F}(B_{uv}-p)]\ge0.
\end{equation}
The explicit failures in $D_F$ will allow a vertex to be tested through
several incoming edges. The global input is the following estimate.

\begin{proposition}\label{main:crossing}
With $c=6$, for all $n\ge1$ and $L\ge4cn+30$ one has
$\Pp^{\mathrm{aux}}_L(O_n)\ge\theta$, where $\theta>0$ is independent
of $n,L$ and is given in \eqref{main:theta}.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{main:theorem} from Proposition~\ref{main:crossing}
and \eqref{main:site}--\eqref{main:bond}]
First couple $X\le q$ on the torus. By conditioning \eqref{main:site}
on the other overlaps alone, the single-site conditional probability
of $q_v=+$ is at least $\gamma_v(q)$. Start $X$ at all minus and $q$
with its correct marginal. At each step choose a uniform site and update
both spins there from their respective conditional probabilities using
the same uniform random variable. The map $\gamma_v$ is increasing, so
the order is preserved. The $q$ marginal is stationary and the finite
Ising chain converges to $\mu_L$ by strict positivity of its updates.
Any subsequential limit gives the desired coupling.

Restrict this coupling to $B_n$. Given the overlaps there, explore the
blue cluster of the origin among the plus sites, starting with the empty
set if $q_o=-$. Use fresh independent uniforms, one per edge and
independent of the site coupling. By a deterministic rule based on the
overlaps and answers so far, test an unqueried edge $uv$ from a reached
vertex $u$ to an unreached plus vertex $v$. Use the uniform for $uv$
with threshold equal to the true probability of a blue bond conditional
on the observed overlaps and answers. This threshold uses no information
from $X$. All previous queries incident to $v$ have failed, since a
success would have reached it. The event specifying the history therefore
has the form $H\cap D_F$ in \eqref{main:bond}. Indeed the restricted
overlaps and all off-star answers determine $H$, and the deterministic
rule imposes no further restriction once the answers are given.
Every history of positive probability thus gives a threshold at least
$p$. Sampling in this way reproduces the exploration law by the chain
rule.

Use the same uniforms at threshold $p$ to define $Y$. When no query
remains, the reached set contains the auxiliary cluster of $o$ on
$X=+$ sites, taken to be empty if $X_o=-$. Otherwise the first edge
of an auxiliary path leaving the reached set would have been tested
and would have succeeded. Hence
\begin{equation}\label{main:transfer}
 \nu_L(O_n^+)\ge \Pp_L^{\mathrm{aux}}(O_n)\ge\theta
 \qquad (L\ge4cn+30).
\end{equation}
Flipping $\tau$ leaves the blue indicators unchanged and exchanges
the signs. For fixed $n$ these are cylinder events on all sufficiently
large tori. Passing first to any periodic joint limit and then taking
$n\to\infty$ in the decreasing crossing events gives both rooted bounds.

\medskip
\noindent\emph{Almost sure existence.}
A positive rooted probability alone would allow a mixture in which one
part has no infinite component. We show that the same comparison works
on that part. In a joint limit let $T_+$ denote the absence of any
infinite plus blue component, using the graph induced by $q=+$.
This event belongs to every $\mathcal E_v$. Deleting $v$ and its
incident edges can split an infinite component into only finitely many
pieces, at least one of which must remain infinite.

Both local inequalities hold in the limit. For \eqref{main:site} test
$\ind\{q_v=+\}-\gamma_v(q)$ against exterior cylinder indicators. For
\eqref{main:bond} put $\ind\{q_u=q_v=+\}$ inside the expectation and
test against arbitrary cylinder indicators in $\mathcal E_v^+$.
Local convergence preserves the resulting undivided inequalities, and
a monotone class argument extends each to its full sigma-field.
If $\nu(T_+)>0$, intersecting the tests with $T_+$ proves the same
inequalities for $\nu(\,\cdot\mid T_+)$.

For $R>n$ use the site coupling under this conditional law on $B_R$.
Sample the overlaps in $B_{R+1}$ and hold those outside $B_R$ fixed
during the updates. Start the interior from its sampled conditional
law. The same projection of \eqref{main:site} applies, since every
neighbor needed for an update is present. A minus boundary for the
auxiliary spins is below any sampled boundary, so the argument yields
a coupling above the Ising model on $B_R$ with minus boundary. Explore
inside $B_n$ as before. We obtain
\[
 \nu(O_n^+\mid T_+)\ge \Pp^{\mathrm{aux},-}_{B_R}(O_n).
\]

To compare the right side with the torus, take
$L\ge\max(4cn+30,2R+4)$ and condition the auxiliary torus spins outside
$B_R$. Couple the two Ising models inside by common-uniform updates in
stationarity. Changing one neighbor can change a plus probability by
at most $\alpha=\tanh K$, since
$\tfrac12(\tanh(u+K)-\tanh(u-K))\le\tanh K$ for every real $u$.
Thus the disagreement probabilities $d_x$ satisfy
$d_x\le\alpha\sum_{y\sim x}d_y$ on $B_R$, with $d_y\le1$ outside.
Iterating $R-n$ times bounds each $d_x$ in $B_n$ by
$(12\alpha)^{R-n}$. This is uniform in the sampled boundary. Use
identical bonds and a union bound to get
\[
 \nu(O_n^+\mid T_+)\ge\theta-|B_n|(12\alpha)^{R-n}.
\]
Letting $R\to\infty$ at fixed $n$ and then $n\to\infty$ contradicts
the definition of $T_+$. The property that every blue edge joins
equal overlaps passes to the limit by \eqref{main:blue}. Replica
symmetry under $\tau\mapsto-\tau$ gives the same conclusion for minus.
Intersecting the two probability-one events proves coexistence.
\end{proof}

\section{Sequential forcing and conditioning}\label{main:sequential}

The inverse-probability weights and the disjoint-set identity used
here appear in graph-stream sampling. Ahmed, Duffield, Neville and
Kompella \cite[Theorem~1]{sampling} use the product of the reciprocal
conditional inclusion probabilities for a prescribed set of edges.
Their covariance identity involves the union of the two sets. For an
attractive law we can bound the mixed moment using only the common
sites. We then need a quantitative estimate on this smaller set.

\subsection{A common order of the spins}

Let $\mu$ be a ferromagnetic Ising law on a finite graph with finite
fields and couplings. Order all vertices once and put
\[
 q_i^*=\mu(X_i=+\mid X_j,\ j<i),\qquad
 U_A=\prod_{i\in A}\frac{\ind\{X_i=+\}}{q_i^*}
\]
for any set of vertices $A$. Here $q_i^*$ is a conditional probability
in the auxiliary model. Write $A+$ for the event that all its spins
are plus. There are two natural procedures supported on $A+$. One
conditions on that event, giving $R_A=\mu(\,\cdot\mid A+)$. The other
samples spins in order using the original conditional kernels except
at sites of $A$, where it sets the spin to plus. Call this law $P_A$.
It leaves the sampling rule unchanged even at a site immediately
preceding a required plus spin.

\begin{lemma}[Sequential forcing]\label{main:forcing}
The density of $P_A$ with respect to $\mu$ is $U_A$. For two sets
$A,A'$ and $I=A\cap A'$, using the same order throughout,
\begin{equation}\label{main:pair}
 \E_\mu[U_AU_{A'}]
   =\E_{P_{A\cup A'}}U_I
   \le \E_\mu U_I^2
   =\frac1{\mu(I+)}
     \E_{R_I}\!\left[\left(\frac{dP_I}{dR_I}\right)^2\right].
\end{equation}
In particular $\E_\mu U_A=1$ and $\E_\mu[U_AU_{A'}]=1$ for disjoint
sets.
\end{lemma}
\begin{proof}
The density follows by multiplying the conditional probabilities in
the two sampling rules. Pointwise,
$U_AU_{A'}=U_{A\cup A'}U_I$. Each $q_i^*$ increases with the previous
spins, as is seen by running common-uniform heat baths on the remaining
vertices with ordered boundary values. Hence sequential sampling with
the same uniforms couples $P_{A\cup A'}$ above $P_I$. On $I+$, which
supports both samples, $U_I$ is decreasing in the remaining spins.
This proves the inequality since $\E_{P_I}U_I=\E_\mu U_I^2$.
On $I+$ the density relative to $R_I$ is $\mu(I+)U_I$, giving the
last identity. If $I$ is empty then $U_I=1$ everywhere.
\end{proof}

\subsection{The price of forcing instead of conditioning}

We return to $\mu=\mu_L$ with the parameters in \eqref{main:parameters}.
Call the sites of $I$ \emph{pins}. For a given order, let $S_k$ count
ordered walks of $k$ edges from a pin to a pin, allowing equal endpoints,
with all internal vertices outside $I$. Require also that the least
vertex in the order occur at a unique time and that this time be internal.
Other vertices may be repeated.

\begin{lemma}\label{main:likelihood}
Suppose each pin has exactly six earlier neighbors. With
$\delta=.001346$ and $\alpha=\tanh K$,
\begin{equation}\label{main:walk}
 \E_\mu[U_AU_{A'}]\le
 \frac{1}{\mu(I+)}
 \exp\!\left\{\delta\sum_{k\ge2}\alpha^{k-2}S_k\right\}.
\end{equation}
\end{lemma}

\begin{proof}
We record the elementary bounds
\begin{equation}\label{main:fields}
 .0278\le K\le .028,\qquad K\le |h|\le .0841,\qquad h<0 .
\end{equation}
For $2K$ use $2x/(2+x)\le\log(1+x)\le x-x^2/2+x^3/3$ at
$x=.057439$. For $|h|$ use $z=(1-e^{2h})/(1+e^{2h})\in(.083,.0838)$
and $z\le\operatorname{atanh}z\le z+z^3/[3(1-z^2)]$.

For a site $i\notin I$ and a past compatible with $I+$, abbreviate
$q=q_i^*$, put $u=R_I(X_i=+\mid X_j,\ j<i)$ and set
\[
 H_i=\frac12\log\frac{u(1-q)}{q(1-u)}.
\]
The local factor in $dP_I/dR_I$ is $q/u$ or $(1-q)/(1-u)$ according
to the sign at $i$. Under $R_I$ its conditional second moment is
\begin{equation}\label{main:bernoulli}
 \frac{q^2}{u}+\frac{(1-q)^2}{1-u}
 =1+4q(1-q)\sinh^2 H_i
 \le\cosh^2 H_i\le e^{H_i^2}.
\end{equation}
The last inequality follows by integrating $\tanh x\le x$ for $x\ge0$.
At pins the factor is one. If $H_i^2\le b_i$ uniformly in compatible
pasts, we can integrate the squared factors from last to first to
bound their product expectation by $\exp(\sum_{i\notin I} b_i)$.

To find such bounds, replace $X_i$ by a boundary value $s\in[-1,1]$
and consider the Ising law on the later vertices with the past fixed.
Let $Z(s)$ be its partition sum and $Z_+(s)$ the sum restricted to
plus spins on future pins. Include the interactions with $s$ in these
sums. The factors involving only $i$ and its past cancel from the
odds ratio, giving
\[
 2H_i=\log\frac{Z_+(1)}{Z(1)}-\log\frac{Z_+(-1)}{Z(-1)}.
\]
Write $d_x(s)$ for the mean spin at $x>i$ in the restricted law minus
its mean in the unrestricted law. Monotone coupling gives
$d_x(s)\ge0$. Differentiation gives
\begin{equation}\label{main:integral}
 H_i=\frac K2\int_{-1}^1\sum_{\substack{x\sim i\\x>i}}d_x(s)\,ds .
\end{equation}

At a future pin $x$ the unrestricted mean is at least $-.31$,
uniformly in $s$ and the past. Indeed, lower the field to $-.0841$
and fix all six neighbors earlier than $x$ to minus. This lowers
any boundary values already imposed at these neighbors, including
$s$ if adjacent, and fixes the rest by monotone conditioning.
The six remaining neighbors are free, each with mean at least
$-\tanh(.0841+12\cdot .028)\ge-.401$ by the single-site formula.
The conditional field at $x$ is now everywhere nonpositive. Convexity
of $\tanh$ on this half-line and Jensen's inequality bound the mean
at $x$ below by
\[
 -\tanh(.0841+6\cdot .028\cdot1.401)\ge-.31.
\]
Both comparisons follow from $\operatorname{atanh}z\ge z+z^3/3$
for $0\le z<1$. Thus $d_x(s)\le1.31$ at a future pin.
At every other future vertex, in the monotone coupling the probability
of a disagreement at $y$ is $d_y(s)/2$, and one changed neighbor alters
the conditional mean by at most $2\alpha$. Consequently
\[
 d_x(s)\le\alpha\sum_{\substack{y\sim x\\y>i}}d_y(s).
\]

Iterate until the first future pin. The remainder tends to zero since
$12\alpha<1$ and the differences are bounded by two. Let $w_{i,k}$
be the number of $k$-edge walks from $i$ to a future pin whose internal
vertices are later than $i$ and outside $I$. Equation~\eqref{main:integral}
gives a deterministic bound
\[
 0\le H_i\le 1.31K\sum_{k\ge1}w_{i,k}\alpha^{k-1}.
\]
Square this bound and sum over $i\notin I$. For each ordered pair
of walks reverse the first and concatenate it with the second at $i$.
The unique time of the least vertex recovers the join and hence both
walks, even when the endpoint pins coincide. In particular there is
no factor counting possible split times. Thus
\[
 \sum_{i\notin I}\left(\sum_{k\ge1}w_{i,k}\alpha^{k-1}\right)^2
 =\sum_{k\ge2}\alpha^{k-2}S_k.
\]
Apply \eqref{main:bernoulli} backwards and use
$(1.31\cdot .028)^2\le\delta$ in \eqref{main:pair}.
\end{proof}

\section{Paths and the cost of an intersection}\label{main:paths}

Split $\mathbb Z^6$ into three lateral and three forward coordinates.
A lateral word $w$ is a sequence of signed coordinate steps in
$\mathbb Z^3$, of length $|w|\le c=6$, in which no coordinate occurs
with both signs. Include the empty word. Write $P_k(w)$ for the
sum of the first $k$ letters, with $P_0(w)=0$. Starting at the origin,
make $n$ independent macrosteps. In each, follow a word with law
\begin{equation}\label{main:word}
 \Pp(w)=\frac{y^{|w|}}{\sum_{\widetilde w}y^{|\widetilde w|}},
 \qquad y=\frac{13}{100},
\end{equation}
then take one independent uniform positive forward coordinate step.

The level is the sum of the forward coordinates. On level $a<n$ the
path has one forward vector $F_a$ and visits all positions of its
lateral word, including the start and finish. Level $n$ consists
of the final point. The distance within a word equals the absolute
difference of the two indices, and $|F_b-F_a|_1=|b-a|$. In particular
the path is simple. Its lateral coordinates lie in $[-cn,cn]$ and
its forward coordinates in $[0,n]$. For $L\ge4cn+30$ take centered
representatives on the torus. The paths and all walks of length at
most four from their vertices lie strictly inside the representative
cube. Intersections, shared edges and these short walks can therefore
be counted in the lift. The endpoint has torus distance at least $n$
from $o$, so the path up to its first visit to $\partial B_n$ stays
in $B_n$.

Take any two such paths with vertex sets $A,A'$ and put $I=A\cap A'$,
$N=|I|$. Let $E_\ell$ and $E_f$ be the numbers of shared undirected
lateral and forward edges, respectively, and $E=E_\ell+E_f$.
The graph on $I$ of shared edges is a subgraph of the first path,
hence a forest of paths with $N-E$ components including isolated pins.
Other lattice edges between pins do not enter $E$.

Order the sites of the entire torus by increasing level in centered
coordinates, breaking ties first by forward vector in a fixed order
and then lexicographically by the lateral coordinates multiplied by
three independent fair signs. Use a fresh sign triple on each level.
Choose this order once, independently of the spins and bonds, for
all paths. Every pin has exactly six earlier neighbors, three backward
and three lateral.

\begin{proposition}[Cost of a pair of paths]\label{main:cost}
For $L\ge4cn+30$ the average over this common order satisfies
\begin{equation}\label{main:costbound}
 \E_{\mathrm{ord}}\E_{\mu_L}[U_AU_{A'}]
 \le r^{-(N-E)}r_c^{-E}.
\end{equation}
\end{proposition}

\subsection{Counting walks between pins}

Write $I_a$ for the pins at level $a$. They lie on one word of the
first path. At lateral distance $b$ from any fixed lateral point
there are at most $b+1$ pins on this level. Indeed their indices
have the same parity and span at most $2b$ by the triangle inequality.
At positive lateral distance from a pin on the same level there are
at most two, by the distance formula within a word. Thus from each
pin the number of pins at total distance $b$ for $1\le b\le4$ is at
most
\begin{equation}\label{main:packing}
 2+2\sum_{j=1}^b(b-j+1)=2+b(b+1),
\end{equation}
where $j$ is the absolute level difference.

\begin{lemma}\label{main:short}
With the walk counts of Lemma~\ref{main:likelihood},
\begin{align}
 \E_{\mathrm{ord}}e^{\delta S_2}
 &\le \exp\{\delta(9.15N-1.525E_\ell-3.1E_f)\},
 \label{main:twosteps}\\
 \sum_{k\ge3}\alpha^{k-2}S_k&\le 5.70N .
 \label{main:longsteps}
\end{align}
\end{lemma}

\begin{proof}
A length-two return from a pin must have an earlier neighbor as its
middle vertex. There are six choices before the requirement that the
middle lie outside $I$. Each shared edge excludes the earlier endpoint
as a middle for the later one. Thus at most $6N-E$ returns qualify.

For distinct endpoints let $X_a$ count the ordered walks in $S_2$
with middle at level $a$. A later endpoint is a lateral neighbor on
level $a$ or a forward neighbor on level $a+1$. Two distinct forward
neighbors have different forward vectors and cannot both be pins.
We treat the remaining two cases separately.

\smallskip
\noindent\emph{Two lateral endpoints.}
Their indices in the first word differ by two. Hence there are at
most $N$ unordered pairs over all levels, indexed by the earlier
position along the word. Each pair has at most two possible middles,
one of which is the intermediate word vertex. For this particular
middle to lie outside $I$, the first endpoint's outgoing lateral
edge on the first path must be unshared. Each of the $E_\ell$ shared
lateral edges has a distinct such starting pin along the first path,
even if the second path traverses the edge backwards. Thus at most
$N-E_\ell$ intermediate word vertices qualify, and at most $N$
alternative middles. A middle between collinear endpoints cannot be
earlier than both in the reveal order. At a right angle, two independent
coordinate signs have to be specified, of probability $1/4$. Counting
both orientations, the expected contribution is at most
$2(2N-E_\ell)/4=N-E_\ell/2$.

\smallskip
\noindent\emph{One lateral and one forward endpoint.}
The forward endpoint $z$ at level $a+1$ fixes the lateral position
of the middle. Its forward vector must be $F_a$, that of the lateral
endpoint. If $z$ has an incoming shared forward edge this places the
middle in $I$, which is forbidden. There remain at most $N-E_f$
choices of $z$. At most two pins at level $a$ are at lateral
distance one from the prescribed middle. Each comparison to make
the middle earlier than such a pin has probability $1/2$. Counting
both orientations gives expected contribution at most $2(N-E_f)$.

\smallskip
Only the signs on level $a$ affect $X_a$, so the $X_a$ are independent.
The same counts without the order restrictions give
\[
 X_a\le4|I_a|+4|I_{a+1}|\le56,\qquad
 \sum_a\E_{\mathrm{ord}} X_a\le 3N-E_\ell/2-2E_f.
\]
By convexity on $[0,56]$,
\[
 \E_{\mathrm{ord}}e^{\delta X_a}
 \le 1+\frac{e^{56\delta}-1}{56}\E_{\mathrm{ord}}X_a
 \le \exp(1.05\delta\,\E_{\mathrm{ord}}X_a).
\]
For the last step use $(e^u-1)/u\le(1-u/2)^{-1}$ at $u=56\delta$,
by comparison of power series. Multiplying over levels and inserting
the deterministic return bound gives \eqref{main:twosteps}.

For length three, \eqref{main:packing} allows four adjacent pins and
fourteen at distance three per start. At adjacency, a walk avoiding
its endpoints internally must go around three sides of a square,
with ten choices of the initial perpendicular step. At distance
three, there are at most six permutations of the steps. Thus
$S_3\le(4\cdot10+14\cdot6)N=124N$.

Write $M_0$ for torus adjacency. Count all four-step walks, dropping
the order and avoidance constraints. A return has
$6\cdot6+\binom62\cdot24=396$ possibilities, according as it uses one
or two axes. For a given endpoint at distance two the two required
steps may be along one axis or two. Inserting a cancelling pair and
permuting gives respectively $4+5\cdot12$ or $2\cdot12+4\cdot24$
possibilities, both at most $120$. At distance four the bound is $24$.
Using \eqref{main:packing} gives
\[
 \|M_0^2\ind_I\|_2^2
 =\langle\ind_I,M_0^4\ind_I\rangle
 \le(396+8\cdot120+22\cdot24)N=1884N .
\]
For $k\ge4$ the full count
$\langle M_0^2\ind_I,M_0^{k-4}M_0^2\ind_I\rangle$ bounds $S_k$,
so $S_k\le1884N\cdot12^{k-4}$ by the operator norm on the torus.
This also includes walks crossing a periodic seam. Since
$\alpha\le .028$, the left side of \eqref{main:longsteps} is at most
\[
 N\left(124\cdot .028+
       \frac{1884\cdot .028^2}{1-12\cdot .028}\right)\le5.70N .
 \qedhere
\]
\end{proof}

\subsection{The gain on shared edges}

\begin{proof}[Proof of Proposition~\ref{main:cost}]
Lemmas~\ref{main:likelihood} and~\ref{main:short} yield
\begin{equation}\label{main:loss}
 \E_{\mathrm{ord}}\E_{\mu_L}[U_AU_{A'}]
 \le\frac{\exp\{.0201(N-E)+.0180E\}}{\mu_L(I+)}.
\end{equation}
Indeed $\delta\cdot14.85<.0201$ and
$\delta(14.85-1.525)<.0180$, and $E\le N$.

Write $\rho=\mu_L(X_o=+)$. The mean-field bound
\cite[Lemma~3.22]{peiBlue} gives $\rho\ge(1-m)/2$ if $h<0$,
$0\le K\le |h|$, $12K<1$ and $\tanh(|h|+12Km)\le m$ for $0<m<1$.
By \eqref{main:fields} we can take $m=.126$, since
\[
 |h|+12K\cdot .126\le .126436<.126+.126^3/3
 \le\operatorname{atanh}(.126).
\]
Hence $\rho\ge .437$.

For adjacent vertices $x,y$ put $a=\mu_L(X_y=+\mid X_x=+)$.
Removing their coupling leaves a ferromagnet, so the conditional
probability of $X_y=+$ given $X_x=+$ is at least that given $X_x=-$.
Equivalently the cross-product ratio of the two-spin table is at
least one. Restoring the coupling multiplies that ratio by $e^{4K}$.
With equal one-site marginals, this gives
\[
 \frac{a(1/\rho-2+a)}{(1-a)^2}\ge e^{4K}.
\]
The left side increases in $a$ on the feasible range and decreases
in $\rho$. At $\rho=.437$, $a=.4523$ it is less than
$1+.1112+.1112^2/2\le e^{4K}$, so $a\ge .4523$.

Expose the pins component by component in the shared-edge forest,
starting each path at one end. Conditioning on additional plus spins
can only raise the probability of plus. The first pin of each component
has conditional probability at least $\rho$ and every subsequent pin
at least $a$, by conditioning first on its predecessor. Therefore
\[
 \mu_L(I+)\ge(.437)^{N-E}(.4523)^E .
\]
Now $(.437)(1-.0201)>r$ and $(.4523)(1-.0180)>r_c$.
Using $e^{-x}\ge1-x$ in \eqref{main:loss} proves the claim.
\end{proof}

\section{A finite matrix for collisions}\label{main:matrix}

Draw the common order independently of the auxiliary model. Let
$\E_\gamma$ average over the path law of Section~\ref{main:paths},
keeping the order, spins and bonds fixed. Define
\[
 T=\E_\gamma\left[
 U_{V(\gamma)}\prod_{e\in E(\gamma)}\frac{Y_e}{p}
 \right],
\]
where $V(\gamma)$ and $E(\gamma)$ are the vertex and edge sets of the
path. For each order $\E_{\mathrm{aux}} T=1$ by Lemma~\ref{main:forcing}
and bond independence. Also $T>0$ implies $O_n$ by stopping the path
at its first visit to the sphere. For two independent paths $\gamma,\gamma'$
the shared bonds cost $p^{-E}$, since each shared edge occurs twice.
Averaging over the common order in Proposition~\ref{main:cost} therefore
gives
\begin{equation}\label{main:second}
 \E_{\mathrm{ord}}\E_{\mathrm{aux}}T^2
 \le \E_{\gamma,\gamma'}
 \left[r^{-N}\left(\frac r{r_cp}\right)^E\right].
\end{equation}

\subsection{One step of the pair}

Let $Z_j=(A_j,D_j)$ be the position of the first path minus that of
the second after $j$ macrosteps, starting at zero. Its state space is
\[
 \mathcal Z=\mathbb Z^3\times
 \{D\in\mathbb Z^3:D_1+D_2+D_3=0\},
\]
where the subscripts in the constraint denote coordinates. The free
transition kernel $P$ from $z=(A,D)$ uses two independent words $w,w'$
and independent uniform forward choices $e_i,e_{i'}$ from the coordinate
basis. The output is
\[
 A_{\rm next}=A+P_{|w|}(w)-P_{|w'|}(w'),\qquad
 D_{\rm next}=D+e_i-e_{i'} .
\]
On $D=0$ define the following counts for this step.
\begin{itemize}
\item $N_V$ counts matches
$A+P_k(w)=P_{k'}(w')$ with $0\le k\le|w|$ and $0\le k'\le|w'|$.
Both starts and both finishes are included, with an empty word giving
just one position.
\item $N_E$ counts pairs of matches at successive indices along $w$
whose corresponding indices along $w'$ differ by one in absolute value.
Each shared lateral edge is counted once, including a traversal in
opposite directions.
\item $N_f=\ind\{A_{\rm next}=0,\ i=i'\}$ counts a common forward edge.
\end{itemize}
On $D\ne0$ set all three counts to zero. Entering $D_{\rm next}=0$
from distinct forward positions cannot give a shared forward edge,
since the tails differ. A coincidence after the forward step is counted
at the next word, or at the terminal point. Thus, summing over steps,
\[
 N=\sum_{j=1}^n N_{V,j}+\ind\{Z_n=0\},\qquad
 E=\sum_{j=1}^n(N_{E,j}+N_{f,j}).
\]
Use the weight and excess kernel
\begin{equation}\label{main:kernel}
 W=r^{-N_V}\left(\frac{r}{r_cp}\right)^{N_E+N_f},\qquad
 Q(z,z')=\E_z[(W-1)\ind\{Z_1=z'\}].
\end{equation}
Here $Q$ denotes a kernel, separate from the spatial overlap of
Section~\ref{main:intro}. The expectation retains the full words even
when several word pairs give the same transition. Since $r\ge r_cp$,
$W\ge1$. Equation~\eqref{main:second} gives
\begin{equation}\label{main:terminal}
 \E_{\mathrm{ord}}\E_{\mathrm{aux}}T^2
 \le r^{-1}\E_0\prod_{j=1}^n W_j .
\end{equation}

A nonzero excess requires a match of two word positions. Taking the
prefixes up to that match gives $|A|_1\le2c$, and taking the remaining
suffixes gives $|A_{\rm next}|_1\le2c$. Thus the only possible nonzero
rows of $Q$ belong to the finite set
\[
 C=\{(A,0):|A|_1\le2c\}.
\]
The outgoing forward offset is zero or one of the six differences
$e_i-e_{i'}$ for $i\ne i'$. There is no cost when two disjoint
words come close without meeting.

\subsection{The Green function}

Let $G=\sum_{j\ge0}P^j$. To check that every entry is finite, let
$\phi(\xi)$ be the characteristic function of the endpoint of one
lateral word, and $\pi_0,\pi_1$ the probabilities of the empty word
and of one specified signed one-letter word. The lateral difference
has characteristic function $|\phi(\xi)|^2$. Retaining just the
ordered pairs of an empty word and a one-letter word yields
\[
 1-|\phi(\xi)|^2\ge4\pi_0\pi_1\sum_{i=1}^3(1-\cos\xi_i)
 \ge a|\xi|^2,\qquad a=\frac{8\pi_0\pi_1}{\pi^2},
 \qquad \xi\in[-\pi,\pi]^3.
\]
Here $|\cdot|$ denotes the Euclidean norm. Drop the redundant third
coordinate of the forward difference. Its transform has deficit
\[
 1-\frac{|1+e^{iu}+e^{iv}|^2}{9}
 =\frac29\big[(1-\cos u)+(1-\cos v)+(1-\cos(u-v))\big]
 \ge b(u^2+v^2),\quad b=\frac4{9\pi^2}
\]
for $u,v\in[-\pi,\pi]$. Both transforms are nonnegative and their
product gives the joint transform by independence. For $j\ge1$
Fourier inversion bounds any transition by the integral of the
$j$th power of this product with normalized Lebesgue measure.
Using $1-x\le e^{-x}$ and extending the Gaussian integral to
$\mathbb R^5$ gives
\[
 P^j(z,z')\le(4\pi a)^{-3/2}(4\pi b)^{-1}j^{-5/2},\qquad
 \sum_{j>J}P^j(z,z')\le
 \frac{2(4\pi a)^{-3/2}(4\pi b)^{-1}}{3J^{3/2}}\quad(J\ge1).
\]
The exponent $5/2$ comes from keeping both parts of the displacement.
For the numerical bound Section~\ref{sec:arith} uses a sharper estimate
of the remainder.

\subsection{Summing the collisions}

Define the finite matrix and column
\begin{equation}\label{main:matrixdef}
 M=(QG)_{C,C},\qquad \eta=(Q\ind)_C ,
\end{equation}
where $\ind$ here is the all-ones column. The arithmetic assertion
needed from Section~\ref{sec:arith} is that for the exact parameters
\eqref{main:parameters} and word law \eqref{main:word} there are a
strictly positive column $v$ on $C$ and a number $\lambda$ such that
\begin{equation}\label{main:contract}
 Mv\le\lambda v\quad\text{coordinatewise},\qquad 0\le\lambda<.982 .
\end{equation}
For clarity, $M$ commutes with simultaneous signed permutations of
the lateral coordinates. One can therefore take $v$ constant on each
orbit and check one starting representative per orbit by \emph{summing}
the matrix entries over each target orbit. The law and the match
conditions are invariant under simultaneous permutations of the
forward coordinates as well. In computing $G$ from a nonzero outgoing
forward difference to forward zero the six choices all give the same
value. Their total probability before weighting is $2/3$, and equal
forward choices have probability $1/3$.

\begin{proof}[Proof of Proposition~\ref{main:crossing}]
Expand $\prod_{j=1}^n[1+(W_j-1)]$ by selecting the times carrying an
excess. A free step has kernel $P$, a selected step has kernel $Q$,
and the final run of free steps sums to one at its prescribed length.
For $k\ge1$ selected steps there are $k$ free gaps before and between
them. Their lengths $\ell_1,\ldots,\ell_k$ can be zero, and their
sum is at most $n-k$. The contribution for these lengths is
\[
 (P^{\ell_1}Q P^{\ell_2}Q\cdots P^{\ell_k}Q\ind)(0).
\]
All entries are nonnegative. Extending each of these gaps independently
to all nonnegative lengths inserts one $G$ before each $Q$. Since every
selected step starts in $C$, the resulting upper bound is
$G(0,C)M^{k-1}\eta$. In particular the factor iterated on $C$ is
$QG$, with free motion following a selected step.

Set $m_*=\max_{z\in C}\eta_z/v_z$. By \eqref{main:contract},
$M^j\eta\le m_*\lambda^j v$, so
\begin{equation}\label{main:theta}
 \E_0\prod_{j=1}^nW_j
 \le 1+G(0,C)\sum_{j\ge0}M^j\eta
 \le 1+\frac{G(0,C)v}{1-\lambda}\,m_*=:H,\qquad
 \theta=\frac rH>0 .
\end{equation}
This bound is independent of $n,L$. Since $T=0$ outside $O_n$,
Cauchy--Schwarz on the joint space of auxiliary variables and order
gives $1\le\Pp_L^{\mathrm{aux}}(O_n)\E_{\mathrm{ord}}\E_{\mathrm{aux}}T^2$.
Equation~\eqref{main:terminal} finishes the proof.
\end{proof}

\section{Local comparison at a vertex}\label{sec:local}

A vertex on the frontier of a blue cluster may already have been tested
from several directions. A failed test can change the law of the signs
on its incident edges. We first isolate this change in a product of
one-edge factors. The two Gibbs normalizations give an additional factor
that depends on the whole star. We use the noisy-cavity reduction and
the two finite tests of \cite[Sections~3.1 and~3.4]{peiBlue}, giving
the argument and the dimension-six data here.

Fix a vertex $v$ on a torus of side $L\ge4$. Its star consists of the
edges $vi$ for $i\in N(v)$. Write $\mathcal E_v$ for the $\sigma$-field generated
by the overlaps away from $v$ and the blue indicators off the star,
and $\mathcal E_v^+=\mathcal E_v\vee\sigma(q_v)$. Put
\[
 g=e^{2K}=\frac{1057439}{10^6},\qquad b=e^{2h}=\frac{169091}{200000},
 \qquad S=\sum_{i\in N(v)}q_i .
\]
The two inequalities we prove under $\nu_L$ are
\begin{align}
 \nu_L(q_v=+\mid\mathcal E_v)&\ge \frac{bg^S}{1+bg^S},
       \label{local:site}\\
 \E_{\nu_L}\big[\ind_H\ind_{D_F}(B_{uv}-p)\big]&\ge0,\qquad
       p=\frac{3179}{10000} .\label{local:bond}
\end{align}
Here $u\in N(v)$, $F\subseteq N(v)\setminus\{u\}$,
$D_F=\bigcap_{i\in F}\{B_{vi}=0\}$, and $H\in\mathcal E_v^+$ is
contained in $\{q_u=q_v=+\}$. In particular $H$ may specify all earlier
answers off the star. For a deterministic exploration rule using the
revealed overlaps and previous answers, the choices of edges are fixed
by that information together with the failures in $D_F$. If a success
always adds its target to the reached set, every earlier query at an
unreached $v$ was a failure. Thus \eqref{local:bond} applies on each
such history once $q_u=q_v=+$ is known, even if some other overlaps
remain hidden.

\subsection{How the two normalizations enter}

Set $t_\beta=\tanh\beta=9/50$ and
\[
 w=e^{2\beta}=\frac{1+t_\beta}{1-t_\beta}=\frac{59}{41},\qquad
 p_A=1-w^{-2},\qquad a=\frac{w^2}{1+w^2},\qquad
 C=\frac{w+w^{-1}}2 .
\]
Realize the activations as independent Bernoulli variables $A_e$ of
parameter $p_A$, independent of the disorder and both replicas. For an
edge $e=xy$ set $s_e=J_e\sigma_x\sigma_y$. The change of variables
$(J,\sigma,\tau)\mapsto(s,\sigma,q)$ has inverse
$J_e=s_e\sigma_x\sigma_y$, $\tau_x=q_x\sigma_x$. Multiplication by
$\sigma$ in the partition sum gives $Z(J)=Z(s)$. As the prior on $J$
is uniform, summing out $\sigma$ now gives
\[
 \nu_L(s,q)\ \propto\
 \exp\!\left(\beta\sum_{xy}s_{xy}(1+q_xq_y)\right)Z(s)^{-2},
 \qquad B_e=A_e\ind_{\{s_e=1,\ q_x=q_y\}} .
\]
Freeze the signs off the star and write $z_i=s_{vi}$. On the graph
with $v$ deleted, let $\xi$ have the Ising law at $\beta$ with the
frozen signs, and denote its partition function by $Z_{\setminus v}$.
Summing over the spin at $v$ gives
\[
 Z(s)=Z_{\setminus v}\,\E_\xi\left[2\cosh\left(
       \beta\sum_{i\in N(v)}z_i\xi_i\right)\right].
\]

We can reduce the coupling inside this expectation. Put
\[
 \vartheta=\tanh(11\beta)=\frac{w^{11}-1}{w^{11}+1},\qquad
 t_c=t_\beta\vartheta=\tanh\beta_c,\qquad w_c=\frac{1+t_c}{1-t_c},
 \qquad f(y)=w_c^{y/2}+w_c^{-y/2}.
\]
No two neighbours of $v$ are adjacent for $L\ge4$, since their
difference is either along two axes or two steps along one axis.
Given the spins outside $N(v)$ on the deleted graph, the $\xi_i$ on
$N(v)$ are therefore independent, with conditional means $m_i$ of
absolute value at most $\vartheta$ by the eleven remaining incident
edges. Given the same spins, take independent signs $\rho_i$ of means
$m_i/\vartheta$. For $\iota=\pm1$, the conditional expectation of
$\exp(\iota\beta\sum_i z_i\xi_i)$ is
\[
 (\cosh\beta)^{12}\prod_i(1+\iota t_\beta z_i m_i)
 =\left(\frac{\cosh\beta}{\cosh\beta_c}\right)^{12}
   \E\left[\exp\!\left(\iota\beta_c\sum_i z_i\rho_i\right)
                \,\middle|\,\xi_{\mathrm{outside}}\right].
\]
Sum over $\iota$, average over the outside spins and symmetrize the law
of $\rho$ by a simultaneous flip, which leaves the hyperbolic cosine
unchanged. For the resulting flip-invariant law $\chi$ we have
\[
 Z(s)=Z_{\setminus v}
 \left(\frac{\cosh\beta}{\cosh\beta_c}\right)^{12} R(z),
 \qquad R(z)=\E_{\chi}f(z\cdot\rho)=R(-z).
\]
Only $R$ uses $w_c$. All other factors in $Z(s)$ are independent of
$z$ and $q_v$. Both tests below hold for every flip-invariant $\chi$.

\subsection{The bond bound after earlier failures}

Condition on the full overlap field and on $(s_e,A_e)$ off the star,
with $q_u=q_v=+$. These data determine every event in $\mathcal E_v^+$.
Before the failures, the conditional weight of $z$ is proportional to
\[
 R(z)^{-2}\prod_{i:\,q_i=q_v}w^{z_i}.
\]
The star activations are still independent. On conditioning further on
$D_F$, a failure on a disagreeing edge costs nothing. For $i\in F$
with $q_i=q_v$ the corresponding factor becomes
\[
 w^{z_i}(1-p_A\ind_{\{z_i=1\}})=w^{-1}
       \qquad(z_i=\pm1).
\]
Thus the weight is a product law multiplied by $R(z)^{-2}$ and
renormalized. In the product law each untested agreeing edge has
positive sign with probability $a$, and all other signs are fair.
The activation at $uv$ retains its original independent law.

Use $u$ as the first coordinate and let $z'$ denote the remaining
eleven signs. Let $X$ and $Y$ be the expectations of $R(1,z')^{-2}$
and $R(-1,z')^{-2}$ under the product law on $z'$ alone. The conditional
success probability at $uv$ is $p_A aX/(aX+(1-a)Y)$. The desired lower
bound is therefore equivalent to
\begin{equation}\label{local:linear}
 Y-\lambda_{\mathrm b}X\le0,\qquad
 \lambda_{\mathrm b}=\frac{w^2(p_A-p)}p .
\end{equation}
It suffices to prove this when all eleven probabilities are $a$.
Indeed the left side is affine in each probability separately. Replacing
each fair coordinate by an equal mixture of probabilities $a$ and
$1-a$ expands it as an average. In each term a coordinate with
probability $1-a$ can be reversed, provided the corresponding coordinate
of $\rho$ is reversed as well. This transformation preserves global
flip invariance of $\chi$.

Under the product law with all probabilities $a$, the mass of $z'$
is $[a(1-a)]^{11/2}w^U$ where $U=\sum_i z'_i$ is odd. Pair $z'$ with
$-z'$ using the representative with $U>0$. Since $R(-1,z')=R(1,-z')$,
the pair contributes to $Y-\lambda_{\mathrm b}X$, apart from the
common positive factor $[a(1-a)]^{11/2}$,
\begin{align*}
 \varphi_U(A,B)&=\frac{\alpha_U}{A^2}-\frac{\gamma_U}{B^2},
       & (A,B)&=(R(1,-z'),R(1,z')),\\
 \alpha_U&=w^U-\lambda_{\mathrm b}w^{-U},
       & \gamma_U&=\lambda_{\mathrm b}w^U-w^{-U}.
\end{align*}
Here $p_A/2<p<p_Aa$ gives $1<\lambda_{\mathrm b}<w^2$, so both
coefficients are positive. Conditional on $\rho_u=1$ under $\chi$,
write $\rho'$ for the remaining signs and $x=z'\cdot\rho'$. Flip
invariance and evenness of $f$ give $(A,B)=\E[\mathbf p_x\mid\rho_u=1]$
with
\[
 \mathbf p_x=(f(x-1),f(x+1)),\qquad
 x\in\mathcal X=\{-11,-9,\ldots,11\}.
\]

For each $U=1,3,\ldots,11$ take numbers $\psi_U(x)$ satisfying
\begin{equation}\label{local:chord}
 \varphi_U\big((1-\theta)\mathbf p_x+\theta\mathbf p_y\big)
 \le (1-\theta)\psi_U(x)+\theta\psi_U(y)
 \qquad (x,y\in\mathcal X,\ 0\le\theta\le1).
\end{equation}
This extends to every mixture of the points. To see it, fix a
barycentre and minimize the mean of $\psi_U$ over probability vectors
with that barycentre. The feasible set is compact. Choose a minimizer
of smallest support. A linear dependence of the columns
$(1,\mathbf p_x)$ on that support would permit a small perturbation
in either direction preserving all constraints. The objective must
then be constant along this line, and moving to an endpoint would
reduce the support. Thus at most three points remain. With three
they form a triangle, on whose edges the affine interpolant of
$\psi_U$ dominates $\varphi_U$. On each segment at fixed $B$ in the
triangle, the difference of $\varphi_U$ and this interpolant is
convex since $\partial_A^2\varphi_U=6\alpha_U/A^4>0$. Its values at
the endpoints are nonpositive, proving the claim. Smaller supports
are covered by \eqref{local:chord} directly.

We may now bound each pair by the conditional mean of
$\psi_U(z'\cdot\rho')$ and sum at fixed $\rho'$. If $\rho'$ has $j$
positive signs and $z'$ has $k_U=(11+U)/2$ positive signs, let $d$
be the number of positive signs of $z'$ at negative signs of $\rho'$.
Then $z'\cdot\rho'=U+2(11-j)-4d$. The required sums are
\begin{equation}\label{local:delta}
 \Delta_j=\sum_U
 \sum_{d=\max(0,k_U-j)}^{\min(k_U,11-j)}
 \binom{11-j}{d}\binom{j}{k_U-d}
 \psi_U\big(U+2(11-j)-4d\big)\le0
 \qquad (0\le j\le11).
\end{equation}
The two binomial coefficients count the choices in the negative
and positive positions of $\rho'$. Averaging \eqref{local:delta}
over $\rho'$ gives \eqref{local:linear}. Multiplying the conditional
bound by the mass of each history and summing over those in $H$
proves \eqref{local:bond}, with null histories contributing zero.

\subsection{The site bound}

Here we condition on the overlaps away from $v$ and on $(s_e,A_e)$ off
the star. We use no information about incident blue edges. Partition
$N(v)$ according to the sign of $q_i$ into blocks $N_+,N_-$ of sizes
$k,n$ with $n=12-k$ and $S=k-n$. Let $\pi^\pm$ be the product law on
$z$ with probability $a$ of positive sign in $N_\pm$ and $1/2$ in the
other block. Each agreeing edge has total weight $w+w^{-1}=2C$ before
the factor $R^{-2}$, and a disagreeing edge has total weight $2$.
The conditional odds of $q_v=+$ against $q_v=-$ are therefore
\[
 C^S\frac{\E_{\pi^+}R^{-2}}{\E_{\pi^-}R^{-2}}.
\]
The same $R$ occurs in both expectations. For $\Lambda_k=b(g/C)^S$
we need
\begin{equation}\label{local:odds}
 \sum_z\big(\pi^+(z)-\Lambda_k\pi^-(z)\big)R(z)^{-2}\ge0 .
\end{equation}

Index $z$ by its two counts $i=(i_+,i_-)$ of positive signs in the
blocks, with $0\le i_+\le k$ and $0\le i_-\le n$. The signed mass per
pattern and the size of the class are
\[
 d_i=\frac{a^{i_+}(1-a)^{k-i_+}}{2^n}
      -\Lambda_k\frac{a^{i_-}(1-a)^{n-i_-}}{2^k},
 \qquad M_i=\binom{k}{i_+}\binom{n}{i_-}.
\]
Since $R(-z)=R(z)$ we may replace $d_i$ in \eqref{local:odds} by
$\delta_i/M_i$, where
\[
 \delta_i=\tfrac12 M_i\big(d_i+d_{(k-i_+,n-i_-)}\big).
\]
Do this before separating the signs of the coefficients.

Fix a pattern $\rho$ with counts $\ell=(\ell_+,\ell_-)$.
Let $R_{\ell i}$ and $Q_{\ell i}$ be the uniform averages, over $z$
in class $i$, of $f(z\cdot\rho)$ and $f(z\cdot\rho)^{-2}$,
respectively. For the calculation, in a block of size $m$ with $l$
positive entries of $\rho$ and $j$ of $z$, the contribution to
the dot product is
\[
 m-2(l+j-2x) \quad\text{with multiplicity}\quad
 \binom{l}{x}\binom{m-l}{j-x},
 \qquad \max(0,l+j-m)\le x\le\min(l,j).
\]
Indeed $x$ counts positions positive in both patterns. Add the two
contributions and multiply their multiplicities, evaluating the
function on the sum and dividing the resulting weighted sum by $M_i$.
This also handles an empty block.

For $\delta_i>0$ choose $c_i>0$ and use the tangent bound
$R(z)^{-2}\ge 3/c_i^2-2R(z)/c_i^3$. For $\delta_i<0$, Jensen's
inequality gives $R(z)^{-2}\le\E_\chi[f(z\cdot\rho)^{-2}]$, which
gives a lower bound after multiplication by $\delta_i$. Thus the
left side of \eqref{local:odds} is at least the $\chi$-average of
\begin{equation}\label{local:gamma}
 \Gamma_{k,\ell}=
 \sum_{\delta_i>0}\delta_i\frac{3c_i-2R_{\ell i}}{c_i^3}
 +\sum_{\delta_i<0}\delta_i Q_{\ell i}.
\end{equation}
Nonnegativity for every $k,\ell$ gives conditional odds at least
$C^S\Lambda_k=bg^S$. Since the conditioned data determine
$\mathcal E_v$ and $S$ is $\mathcal E_v$-measurable, averaging the
corresponding probability bound proves \eqref{local:site}.

\subsection{Rational verification of the two bounds}\label{local:checks}

The tables below specify the witnesses for \eqref{local:chord},
\eqref{local:delta} and \eqref{local:gamma}. All powers of $w_c$ in
these checks are integral because the arguments of $f$ are even.
The entries in the first table are $10^{12}\psi_U(x)$.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$x$ & $U=1$ & $U=3$ & $U=5$ & $U=7$ & $U=9$ & $U=11$\\
\midrule
$-11$ & $122327908235$ & $-15334087137$ & $-121003687174$ & $-283551181560$ & $-588360168685$ & $-1189769417764$ \\
$-9$ & $-3965121816$ & $-116837380815$ & $-240337170321$ & $-386851151063$ & $-667357039049$ & $-889395345474$ \\
$-7$ & $-81365459772$ & $-183414092402$ & $-286897364931$ & $-328327354744$ & $-469681373206$ & $-356391057936$ \\
$-5$ & $-128605884946$ & $-223600951169$ & $-251191064347$ & $-217947488309$ & $27499442868$ & $99937074874$ \\
$-3$ & $-153012941643$ & $-206320580352$ & $-156047665277$ & $-24514322765$ & $363043868766$ & $505162424555$ \\
$-1$ & $-156612517338$ & $-151493940485$ & $-42062083773$ & $221132585968$ & $578632165337$ & $839824657086$ \\
$1$ & $-121642456809$ & $-79221099922$ & $66332435946$ & $367278314186$ & $719999905183$ & $1303482661786$ \\
$3$ & $-61649726723$ & $4463925081$ & $142318777099$ & $432076619198$ & $865277019752$ & $1626959138687$ \\
$5$ & $29537145163$ & $110240533190$ & $184331130102$ & $423739974641$ & $880714517078$ & $1798370839348$ \\
$7$ & $172515323141$ & $228047536763$ & $186007307981$ & $340722224608$ & $720159090062$ & $1574418778509$ \\
$9$ & $403881903180$ & $372518546910$ & $216551206813$ & $263142270962$ & $452416583146$ & $1025957233400$ \\
$11$ & $750052585221$ & $571654914819$ & $379643790405$ & $306581859366$ & $443765055860$ & $594031421510$ \\
\bottomrule
\end{tabular}
\end{center}

For each $U$ check the $12$ endpoints by substitution in
\eqref{local:chord}. For each $x<y$ in $\mathcal X$, form linear
polynomials in $s,t$ by
\[
 (A,B)=s\mathbf p_x+t\mathbf p_y,\qquad
 D=s\psi_U(x)+t\psi_U(y).
\]
For $s+t>0$, substituting $\theta=t/(s+t)$ and clearing denominators
reduces \eqref{local:chord} to nonnegativity on $s,t\ge0$ of
\[
 P(s,t)=D A^2 B^2+(s+t)^3(\gamma_U A^2-\alpha_U B^2).
\]
Write $P=\sum_{j=0}^5 a_j s^{5-j}t^j$. The following finite rule
suffices. Accept a list with all $a_j\ge0$. Otherwise reject if
$a_0<0$, $a_5<0$ or the subdivision depth has reached $12$, starting
at depth zero. In every other case require both lists
$T(a)$ and $T(a_5,\ldots,a_0)$ to pass at the next depth, where
\[
 T(a)_j=2^{-j}\sum_{i=0}^j\binom{5-i}{j-i}a_i .
\]
These are the coefficients after the substitutions
$(s,t)\mapsto(s+t/2,t/2)$ and $(s,t)\mapsto(t/2,s+t/2)$.
Their images cover the nonnegative quadrant. Coefficient nonnegativity
on the resulting pieces proves the inequality on each closed chord.

With rational arithmetic this test accepts all $396$ chords, and all
$72$ endpoint checks pass. Substitution in the $12$ sums
\eqref{local:delta} gives
\[
 \max_j\Delta_j=-\frac{93389057}{125000000000} .
\]

For the site check, sort the $m_k$ pairs $(i_+,i_-)$ with
$\delta_i>0$ in increasing lexicographic order, with $i_+$ first.
The next table gives $10^{10}c_i$ in that order, reading across
successive rows of the same $k$. Only the first $\lceil m_k/2\rceil$
entries are displayed. Entry $j$ equals entry $m_k+1-j$ with numbering
starting at one.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$k$ & $m_k$ & \multicolumn{6}{c@{}}{Initial entries of the list of $10^{10}c_i$}\\
\midrule
$0$ & $5$ & $24097041597$ & $23886827382$ & $23817129048$ &  &  &  \\
$1$ & $8$ & $23761974761$ & $22864577426$ & $22864577426$ & $23761974761$ &  &  \\
$2$ & $13$ & $24939947738$ & $23547332732$ & $23094129296$ & $23547332732$ & $24939947738$ & $23079219455$ \\
 &  & $22635025556$ &  &  &  &  &  \\
$3$ & $16$ & $24725595877$ & $23784339522$ & $23784339522$ & $24725595877$ & $23761684593$ & $22857122506$ \\
 &  & $22857122506$ & $23761684593$ &  &  &  &  \\
$4$ & $19$ & $26457236702$ & $24968412713$ & $24483941296$ & $24968412713$ & $26457236702$ & $23541522686$ \\
 &  & $23084737748$ & $23541522686$ & $23077284413$ & $22629507263$ &  &  \\
$5$ & $24$ & $28828716269$ & $26704177105$ & $25679489413$ & $25679489413$ & $26704177105$ & $28828716269$ \\
 &  & $24721472310$ & $23772864596$ & $23772864596$ & $24721472310$ & $22853395838$ & $22853395838$ \\
$6$ & $31$ & $31960860231$ & $29077900857$ & $27428915891$ & $26892373217$ & $27428915891$ & $29077900857$ \\
 &  & $31960860231$ & $26454992517$ & $24954750627$ & $24466605610$ & $24954750627$ & $26454992517$ \\
 &  & $23539586279$ & $23079123583$ & $23539586279$ & $22627668092$ &  &  \\
$7$ & $36$ & $32210044819$ & $29818545914$ & $28665246896$ & $28665246896$ & $29818545914$ & $32210044819$ \\
 &  & $28828716269$ & $26688270834$ & $25656042212$ & $25656042212$ & $26688270834$ & $28828716269$ \\
 &  & $24721472310$ & $23765314025$ & $23765314025$ & $24721472310$ & $22853395838$ & $22853395838$ \\
$8$ & $28$ & $32968840332$ & $31084743412$ & $30471753004$ & $31084743412$ & $32968840332$ & $29059750401$ \\
 &  & $27399049397$ & $26858740788$ & $27399049397$ & $29059750401$ & $24945263649$ & $24453343636$ \\
 &  & $24945263649$ & $23077284413$ &  &  &  &  \\
$9$ & $28$ & $34271688420$ & $32935628923$ & $32935628923$ & $34271688420$ & $29781895325$ & $28620867493$ \\
 &  & $28620867493$ & $29781895325$ & $26676904473$ & $25636922692$ & $25636922692$ & $26676904473$ \\
 &  & $23761684593$ & $23761684593$ &  &  &  &  \\
$10$ & $24$ & $39535549678$ & $39344964245$ & $39690791220$ & $32805581588$ & $32619592122$ & $32937488266$ \\
 &  & $28078063046$ & $27893699071$ & $28181811943$ & $24958502074$ & $24770723083$ & $25030086697$ \\
$11$ & $20$ & $49649650097$ & $48822428981$ & $39204633200$ & $38662499641$ & $31805177867$ & $31459703597$ \\
 &  & $26766676872$ & $26557767896$ & $23630398652$ & $23519397075$ &  &  \\
$12$ & $10$ & $79546750102$ & $57462884118$ & $42126320186$ & $31739369222$ & $25083991037$ &  \\
\bottomrule
\end{tabular}
\end{center}
All entries are positive. For each $k=0,\ldots,12$, take every
$0\le\ell_+\le k$ and $0\le\ell_-\le12-k$. Compute the two block
averages as above. To keep the denominators small, replace each
signed summand $z$ in \eqref{local:gamma}, including its factor
$\delta_i$, by $10^{-16}\lfloor10^{16}z\rfloor$. Summing gives
lower bounds on all $\sum_{k=0}^{12}(k+1)(13-k)=455$ quantities.
The minimum of these lower bounds is
\[
 \frac{228767340262}{10^{16}}>0 .
\]
This completes the two comparisons.

\section{A positive vector for the collision matrix}\label{sec:arith}

We verify the remaining matrix inequality for
\[
 c=6,\qquad y=\frac{13}{100},\qquad
 p=\frac{3179}{10000},\qquad r=\frac{428}{1000},\qquad
 r_c=\frac{444}{1000}.
\]
The vector $v$ in Table~\ref{arith:vector} gives
\begin{equation}\label{arith:goal}
 \max_{z\in C}\frac{(Mv)(z)}{v(z)}
 \le \frac{263666454446583}{268628578068224}<0.982,
 \qquad M=(QG)_{C,C}.
\end{equation}
The computation first applies $G$ to this one vector and then weights
the collisions in $Q$. The monotone lateral words are those of
\cite[\emph{Macrostep paths and their geometry}]{peiBlue} with the cap
raised to six. Here the three forward letters give a recurrent
difference walk. We periodize only the lateral coordinates and only
for a finite number of steps, retaining the full lattice for the
remainder. We start with the counts, which also enter a second
calculation constructing the vector.

\subsection{Counting the collisions}

Identify $C$ with the lateral ball $|A|_1\le12$ at forward difference
zero. Write $[A]$ for the orbit of $A$ under signed permutations of its
coordinates. Its representative is the decreasing rearrangement of the
absolute coordinates, with ties allowed. Write $\mathcal D$ for the
set of representatives. Enumerating
$a_1\ge a_2\ge a_3\ge0$ with $a_1+a_2+a_3\le12$ gives
$|\mathcal D|=102$. We extend functions on $\mathcal D$ to be constant
on each orbit, and by zero off $C$.

Let $n_j$ count the allowed words of length $j$. The empty word counts
once. For $j>0$, an unsigned list of axes has two choices of sign for
each used axis. Expanding the product over the three axes of
$2-\ind_{\{\text{axis unused}\}}$ gives
\[
 n_j=8\cdot3^j-12\cdot2^j+6,\qquad
 (n_0,\ldots,n_6)=(1,6,30,126,462,1566,5070).
\]
Write $Z=\sum_{j=0}^6 n_j y^j$.

For $a,b\in\mathcal D$, let $m(a,b,\ell,\nu,e)$ count ordered pairs
of words, of total length $\ell$, starting at the \emph{fixed}
difference $a$ and ending at \emph{any} difference in $[b]$.
We require $\nu=N_V\ge1$ common vertices and $e=N_E$ common
undirected lateral edges. These counts end just before the forward
steps. If there is no common vertex there can be no common forward
edge either, so the excess $W-1$ vanishes.

Here is an enumeration that finds all relevant starting positions
in one pass through a pair of words. Let $P_0,\ldots,P_i$ and
$P'_0,\ldots,P'_j$ be their partial sums starting at zero, so
$\ell=i+j$. Use fresh counters for each pair.
\begin{enumerate}
\item For every $0\le u\le i$ and $0\le w\le j$, increment
$\nu(A)$ at $A=P'_w-P_u$. This is the unique translation that
aligns those vertices. Since both words are simple, each common
vertex is counted just once at that translation.
\item For every pair of steps parallel to the same axis, let $l,l'$
be the two lower endpoints along that axis. Increment $e(l'-l)$.
This translation aligns both endpoints, even for opposite traversals.
\item For each distinct $A$ touched in the first step, form
$B=A+P_i-P'_j$. Add one to the raw count indexed by the representatives
of $A,B$ and by $\ell,\nu(A),e(A)$.
\end{enumerate}
At a match $(u,w)$ we have $B=(P_i-P_u)-(P'_j-P'_w)$, whence
$|A|_1+|B|_1\le\ell\le12$. The common lateral edges form a subgraph
of a simple path, so $0\le e<\nu\le7$. The raw counts include all
starting positions. By simultaneous signed permutation of both words
and displacements, each position in $[a]$ has the same count. Divide
the raw count by $|[a]|$ to obtain $m$. There is no divisor for $[b]$.

Two enumerations gave the same $10\,999$ nonzero entries, including
their multiplicities. Both use the orbit size
$2^k 3!/(3-k)!$ for a word or ordered pair using $k$ axes, since one
can choose the names and signs of these axes freely.
\begin{itemize}
\item In the first, retain representatives of the first word by naming
axes in order of first occurrence and making each first use positive.
Run over all second words and weight each raw increment by the first
word's orbit size. For any image of the first word the transformation
permutes the entire second list. This justifies the weight even when
there are unused axes. To count edges at a match, test whether the step
entering $P_u$ equals the step entering $P'_w$ or the negative of the
step leaving $P'_w$, ignoring missing steps. Each shared edge passes
exactly once, at its terminal vertex in the first word.
\item In the second, name axes and fix first signs on the concatenated
pair with the cut marked. An axis seen in the first word still allows
either sign on first use in the second. Weight by the orbit size of
the pair and use the lower-endpoint rule above.
\end{itemize}
For scale, the first enumeration takes $186\cdot7261$ pairs with at
most $49$ vertex comparisons per pair. The $186$ counts the empty word
and the partitions of $j$ positions into at most three nonempty blocks,
for $1\le j\le6$. The raw array needs at most
$102^2\cdot13\cdot28$ integer counters when indexed by the $28$ possible
$(\nu,e)$ pairs. As checks, at each total length $\ell$ the sum of
the raw counts with $a=0$ equals $\sum_{i+j=\ell}n_i n_j$, with
$i,j$ between zero and six. The sums weighted by $\nu$ and $e$ over
\emph{all} starts are respectively
\[
 \sum_{i+j=\ell}n_i n_j(i+1)(j+1),\qquad
 \sum_{i+j=\ell}n_i n_j\,ij/3.
\]
Each vertex pair has one aligning translation, and each step pair
has one precisely when its axes agree, with frequency $1/3$.

Put $\delta_0=0$ and $\delta_1=e_1-e_2$ in the forward coordinates.
All six nonzero forward differences are equivalent by permutation
for the subsequent return to zero. Set
\[
 B_*=\frac{r}{r_c p},\qquad
 E_\tau=e+\ind_{\{b=0,\ \tau=0\}},\qquad
 W_\tau=r^{-\nu}B_*^{E_\tau},\qquad \tau=0,1 .
\]
The extra edge occurs exactly when the lateral endpoints coincide and
the forward letters agree. For $F_\tau(b)=(Gv)(b,\delta_\tau)$,
invariance of the free walk under lateral signed permutations gives
\begin{equation}\label{arith:row}
 (Mv)(a,0)=
 \sum_{b,\ell,\nu,e}
 \frac{m(a,b,\ell,\nu,e)y^\ell}{3Z^2}
 \left[(W_0-1)F_0(b)+2(W_1-1)F_1(b)\right].
\end{equation}
The two probabilities for the forward letters are $1/3$ and $2/3$.
All coefficients of $F_\tau$ are nonnegative.

\subsection{A uniform Green remainder}\label{arith:tail}

Write $g_n(x)$ for the mass at $x$ of the lateral difference after
$n$ free steps from zero and $u_n(\tau)$ for the probability of
forward difference zero after $n$ steps from $\delta_\tau$.
Independence gives
\[
 G_\tau(x)=\sum_{n\ge0}u_n(\tau)g_n(x),\qquad
 F_\tau(b)=\sum_{x\in C}G_\tau(x-b)v(x).
\]
Here and below $x\in C$ in a lateral sum runs over all displacements,
including every member of each orbit.

For a single forward walk the maximum mass $m_n^*$ occurs at balanced
letter counts. Transferring one unit from the largest to the smallest
count increases the multinomial coefficient if they differ by two or
more. At multiples of three we have
\[
 \frac{(3k+4)m^*_{3k+3}}{(3k+1)m^*_{3k}}
   =\frac{(3k+2)(3k+4)}{(3k+3)^2}<1 .
\]
The next two successive ratios from $3k$ are $(3k+1)/(3k+3)$
and $(3k+2)/(3k+3)$. Starting with $m^*_0=1$ gives
$m_n^*\le1/(n+1)$ for every $n$. Conditioning on one forward walk
then gives $u_n(\tau)\le1/(n+1)$.

Let $\xi$ denote the endpoint of one lateral word, $J=|\xi|_1$.
The sign of each used axis is fixed by the endpoint. Thus for
$j=|x|_1\le6$,
\[
 \Pp(\xi=x)=\frac{y^j}{Z}\frac{j!}{|x_1|!\,|x_2|!\,|x_3|!}.
\]
Three short sums give
\begin{equation}\label{arith:moments}
 Z\le3,\qquad \E[\xi_1^2\ind_{\{J\le3\}}]\ge\frac13,\qquad
 \E[\xi_1^2(1-J^2/108)]\ge\frac49 .
\end{equation}
For an integer check, run over $x_i\ge0$ with $j=\sum_i x_i\le6$
using weights
\[
 t_x=13^j100^{6-j}\,2^{\#\{i:x_i>0\}}
       \frac{j!}{x_1!x_2!x_3!},\qquad T_0=\sum_x t_x=100^6 Z.
\]
The three comparisons are $T_0\le 3\cdot100^6$,
$3\sum_{x:\,|x|_1\le3}t_x x_1^2\ge T_0$ and
$\sum_x t_x x_1^2(108-j^2)\ge48 T_0$.

On $[-\pi,\pi]^3$ set $s=|\theta|_2^2$ and
$\phi(\theta)=\E\cos(\xi\cdot\theta)$. By reflection this is the
characteristic function. For every $t\in\mathbb R$,
$1-\cos t\ge(t^2/2)(1-t^2/12)$, by integrating
$1-\cos t\le t^2/2$ twice. We have $(\xi\cdot\theta)^2\le J^2s$,
and the conditional second moment matrix given $J$ is scalar. Hence
\begin{itemize}
\item For $s\le1/9$, the last moment in \eqref{arith:moments} gives
$1-\phi\ge(4/9)s/2$.
\item For $1/9\le s\le1$, retaining $J\le3$ gives
$1-\phi\ge s(1-3s/4)/6\ge11/648>1/60$ by concavity.
\item For $s\ge1$, retain the six one-letter words. On $[-\pi,\pi]$
we have $1-\cos t\ge(11/24)\min(t^2,1)$ by the same polynomial bound
and monotonicity on $[0,\pi]$. Thus
$1-\phi\ge(2y/Z)(11/24)>1/60$.
\end{itemize}
For $\phi<0$, the empty word gives $1-|\phi|=1+\phi\ge2/Z$.
Consequently $\phi^{2n}\le\exp(-4ns/9)+(59/60)^{2n}$. Fourier
inversion with measure $d\theta/(2\pi)^3$ and extension of the
Gaussian integral to $\mathbb R^3$ give, for $n\ge1$,
\[
 g_n(x)\le(16\pi n/9)^{-3/2}+(59/60)^{2n}
 \le\frac1{12 n^{3/2}}+(59/60)^{2n}.
\]
Here $\pi>3$ and $\sqrt{16/3}>9/4$. Combining the two factors and
integrating the decreasing power from $512$ gives the uniform bound
\begin{equation}\label{arith:remainder}
 \sum_{n>512}u_n(\tau)g_n(x)
 \le\frac1{18\cdot512\cdot22}+
 \frac{(59/60)^{1026}}{513(1-(59/60)^2)}<\frac1{200000}.
\end{equation}
Indeed $\sqrt{512}>22$, the geometric numerator is at most
$e^{-17}<(3/8)^{17}<10^{-7}$ and its denominator exceeds $16$.

\begin{table}[tbp]
\centering
\caption{The positive vector used in both checks. For the representative
$a$ set $v(a)=d_a/2^{51}$. Each integer applies to every point of
the indicated orbit.}\label{arith:vector}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cr@{\qquad}cr@{\qquad}cr@{}}
\toprule
$a$ & $d_a$ & $a$ & $d_a$ & $a$ & $d_a$\\
\midrule
$(0,0,0)$ & 2251799813685248 & $(4,4,4)$ & 546725315 & $(7,0,0)$ & 7984364599 \\
$(1,0,0)$ & 520284924531612 & $(5,0,0)$ & 500177563763 & $(7,1,0)$ & 5074759296 \\
$(1,1,0)$ & 176453341505480 & $(5,1,0)$ & 313008163398 & $(7,1,1)$ & 3251686684 \\
$(1,1,1)$ & 76853620868857 & $(5,1,1)$ & 184814556667 & $(7,2,0)$ & 1980519692 \\
$(2,0,0)$ & 102434020829710 & $(5,2,0)$ & 112353334108 & $(7,2,1)$ & 1331233719 \\
$(2,1,0)$ & 45129758161578 & $(5,2,1)$ & 70360535447 & $(7,2,2)$ & 516455694 \\
$(2,1,1)$ & 23672707209306 & $(5,2,2)$ & 28243614751 & $(7,3,0)$ & 550295117 \\
$(2,2,0)$ & 14104905649767 & $(5,3,0)$ & 30907416264 & $(7,3,1)$ & 344649924 \\
$(2,2,1)$ & 8394643064632 & $(5,3,1)$ & 20079848630 & $(7,3,2)$ & 124965789 \\
$(2,2,2)$ & 3171770398050 & $(5,3,2)$ & 8382958646 & $(7,4,0)$ & 86432897 \\
$(3,0,0)$ & 18593833159081 & $(5,3,3)$ & 2404328905 & $(7,4,1)$ & 62482896 \\
$(3,1,0)$ & 9861755156695 & $(5,4,0)$ & 6687728080 & $(7,5,0)$ & 12496581 \\
$(3,1,1)$ & 5878142893544 & $(5,4,1)$ & 4494014649 & $(8,0,0)$ & 846508850 \\
$(3,2,0)$ & 3527758186174 & $(5,4,2)$ & 1804382414 & $(8,1,0)$ & 530938678 \\
$(3,2,1)$ & 2227745854095 & $(5,4,3)$ & 437380253 & $(8,1,1)$ & 357550389 \\
$(3,2,2)$ & 766966744882 & $(5,5,0)$ & 1144765381 & $(8,2,0)$ & 210789455 \\
$(3,3,0)$ & 931239586060 & $(5,5,1)$ & 723193728 & $(8,2,1)$ & 129405973 \\
$(3,3,1)$ & 544019458815 & $(5,5,2)$ & 262428152 & $(8,2,2)$ & 46862173 \\
$(3,3,2)$ & 205498053400 & $(6,0,0)$ & 69254701792 & $(8,3,0)$ & 43243491 \\
$(3,3,3)$ & 59114784933 & $(6,1,0)$ & 41550658919 & $(8,3,1)$ & 31241450 \\
$(4,0,0)$ & 3175188013919 & $(6,1,1)$ & 26108882872 & $(8,4,0)$ & 7810365 \\
$(4,1,0)$ & 1898549024259 & $(6,2,0)$ & 16061914947 & $(9,0,0)$ & 72938815 \\
$(4,1,1)$ & 1200023594855 & $(6,2,1)$ & 10391462913 & $(9,1,0)$ & 49591924 \\
$(4,2,0)$ & 714137655651 & $(6,2,2)$ & 4313000188 & $(9,1,1)$ & 28821784 \\
$(4,2,1)$ & 418370021288 & $(6,3,0)$ & 4499501001 & $(9,2,0)$ & 14432528 \\
$(4,2,2)$ & 158328298052 & $(6,3,1)$ & 3023571022 & $(9,2,1)$ & 10413818 \\
$(4,3,0)$ & 180605070854 & $(6,3,2)$ & 1203570602 & $(9,3,0)$ & 3471275 \\
$(4,3,1)$ & 112959390951 & $(6,3,3)$ & 291586835 & $(10,0,0)$ & 5945887 \\
$(4,3,2)$ & 45480201396 & $(6,4,0)$ & 955723559 & $(10,1,0)$ & 2892999 \\
$(4,3,3)$ & 13601660144 & $(6,4,1)$ & 602769606 & $(10,1,1)$ & 2082766 \\
$(4,4,0)$ & 38251556322 & $(6,4,2)$ & 218690127 & $(10,2,0)$ & 1041384 \\
$(4,4,1)$ & 24875699011 & $(6,5,0)$ & 120975769 & $(11,0,0)$ & 263988 \\
$(4,4,2)$ & 10401667425 & $(6,5,1)$ & 87476053 & $(11,1,0)$ & 189345 \\
$(4,4,3)$ & 3004329478 & $(6,6,0)$ & 14579344 & $(12,0,0)$ & 15782 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Applying the finite Green sum to the vector}

For $n\ge0$, let $p_{nk}$ be the $\mathrm{Bin}(n,2/3)$ mass at
$k$, and $b_k=4^{-k}\binom{2k}{k}$. For either forward target, the
two walks must have used the first two axes the same number $k$ of
times. Given this, the difference in their counts of the first axis has
the law of a fair binomial of size $2k$ shifted by $-k$, by complementing
the second count. The ratio of its mass at $-1$ to its mass at zero is
$k/(k+1)$. Thus
\begin{equation}\label{arith:forward}
 (u_n(0),u_n(1))=\sum_{k=0}^n p_{nk}^2 b_k
                   \left(1,\frac{k}{k+1}\right).
\end{equation}
In particular $u_n(1)$ concerns a single prescribed root.

Put $S=\sum_{x\in C}v(x)$ and
$L_x(\theta)=\prod_{i=1}^3\cos(x_i\theta_i)$.
Reflections in each coordinate give
\[
 \widehat v(\theta)=\sum_{x\in C}v(x)L_x(\theta),\qquad
 \phi(\theta)=\E L_\xi(\theta).
\]
On the grid $\theta_j=2\pi j/64$ define
\[
 V_\tau(j)=\widehat v(\theta_j)
             \sum_{n=0}^{512} u_n(\tau)\phi(\theta_j)^{2n}.
\]
Reducing lateral positions modulo $64$ replaces $g_n(x-b)$ by
$\sum_{k\in\mathbb Z^3}g_n(x-b+64k)$, an upper bound. Since $v$
is nonnegative, finite Fourier inversion and \eqref{arith:remainder}
give
\begin{equation}\label{arith:action}
 F_\tau(b)\le
 \frac1{64^3}
 \sum_{j\in\{0,\ldots,32\}^3}
 \left(\prod_{i=1}^3 f_{j_i}\right)L_b(\theta_j)V_\tau(j)
 +\frac{S}{200000},
 \qquad
 f_k=\begin{cases}
  1 & k=0,32,\\
  2 & 0<k<32.
 \end{cases}
\end{equation}
The factors $f_k$ combine a frequency with its negative. This uses
reflection symmetry of $V_\tau$ independently in each coordinate.
Although the periodized convolution is nonnegative, the terms of
its Fourier sum can have either sign.

\subsection{Integer instructions for the row check}\label{arith:instructions}

Here are the rounding details to reproduce \eqref{arith:goal}.
Use intervals with endpoints in $U^{-1}\mathbb Z$, $U=2^{56}$.
Round down on the left and up on the right after each operation,
including conversion from a rational. Thus multiplication uses the
minimum and maximum of the four corner products and takes the floor
and ceiling after rescaling. For multiplication by a nonnegative
rational $p'/q'$ apply the two roundings directly to the endpoint
numerators times $p'/q'$. A square root uses integer comparisons of
squares with $U$ times the endpoint numerator. All operations can
be performed with arbitrary-precision integers.

\begin{enumerate}
\item Compute \eqref{arith:forward} from $p_{00}=b_0=1$, using zero
outside the binomial range and
\[
 p_{n+1,k}=(p_{nk}+2p_{n,k-1})/3,\qquad
 b_k=b_{k-1}(2k-1)/(2k).
\]
For each $k$ form $(p_{nk}p_{nk})b_k$, scaling the result by
$k/(k+1)$ for the second sum. Intersect both sums with $[0,1]$.
\item To obtain $c_j=\cos(2\pi j/64)$ start with $c_0=1,c_{16}=0$.
Fill the missing midpoints in $[0,16]$ by successive bisections,
using $c_j=\sqrt{(1+c_{2j})/2}$ and the reflection
$c_{32-i}=-c_i$ for $0\le i\le16$. Round the square root of the
exact half-sum at each endpoint. Complete by $c_{64-i}=c_i$.
Compute $L_x$ by multiplying the three entries in coordinate order
with indices reduced modulo $64$.
\item Compute both transforms on $0\le j_1\le j_2\le j_3\le32$.
In the sum for $\widehat v$ use all $455$ nonnegative triples $x$
with $|x|_1\le12$, multiplying $L_x$ by
$2^{\#\{i:x_i>0\}}v(x)$. For $\phi$ multiply by the enclosure of
$t_x/T_0$ on the smaller ball of radius six. Intersect the product
interval $\phi\phi$ with $[0,1]$ to obtain $R$. For each $\tau$ set
$D=u_{512}(\tau)$ and replace $D$ by $DR+u_n(\tau)$ for $n=511$
down to zero. Enclose $V_\tau$ by $\widehat v D$ and copy this value
to all permutations of $j$. There are $\binom{35}{3}$ sorted
frequencies and $512$ updates per frequency and forward type.
\item For each of the $102$ representatives $b$, sum the upper
endpoints of $L_b V_\tau$ with the integer multiplicities in
\eqref{arith:action}, over $33^3$ frequencies. Divide by $64^3$,
round up and add $S/200000$ rounded up separately. Denote the
result by $H_\tau(b)$. In particular $H_\tau(b)\ge F_\tau(b)\ge0$.
\item For each nonzero count in \eqref{arith:row}, start with
$h=H_\tau(b)$ for each type $\tau$. Multiply successively by
$1000/428$ a total of $\nu$ times and by
$(428\cdot10000)/(444\cdot3179)$ a total of $E_\tau$ times,
rounding up after each multiplication. Subtract the original $h$
exactly to obtain $A_\tau$. This bounds $(W_\tau-1)h$ from above.
Since $W_\tau-1\ge0$ it also bounds $(W_\tau-1)F_\tau(b)$.
Round $(A_0+2A_1)/3$ up, multiply by $100^6/T_0$ twice, by the
integer count $m$ once, and then by $13/100$ a total of $\ell$
times, rounding up at each step. Add the results for each start $a$.
\end{enumerate}

Write the last sums as $R_a/U$. The denominator of the row ratio
in the same units is $U v(a)=32d_a$. Comparing by integer cross
products gives
\[
 \max_{a\in\mathcal D}\frac{R_a}{32d_a}
 =\frac{263666454446583}{268628578068224}
 \quad\text{at }a=(2,2,1).
\]
This proves \eqref{arith:goal} on the representatives and hence
on the full collision set. In particular it gives the required
contraction without an irreducibility assumption.

\subsection{Construction of the vector and a second bound}\label{arith:construction}

For completeness, we give the calculation that produced
Table~\ref{arith:vector}. It builds an upper matrix on $\mathcal D$,
using period $80$ and cutoff $N_*=1000$. This also checks the contraction
with a different remainder. The direct test above only uses the entries
of the table.

Put
\[
 V=\E \xi_1^2,\qquad
 B_4=\max\{\E\xi_1^4,3\E(\xi_1^2\xi_2^2)\},\qquad
 a_*=V-B_4/48,\qquad q_*=1-\frac{47y}{192Z}.
\]
Expanding the fourth power and using signed permutation symmetry gives
$\E(\xi\cdot\theta)^4\le B_4s^2$. Cauchy--Schwarz gives
$\E\xi_1^4\ge\E(\xi_1^2\xi_2^2)$, so
$B_4\le\E(\xi_1^2|\xi|_2^2)\le36V$ and $a_*>0$.
For $s\le1/4$ the same quartic inequality as before yields
$1-\phi\ge Vs/2-B_4s^2/24\ge a_*s/2$. For $s\ge1/4$,
$\sum_i(1-\cos\theta_i)\ge47/384$. Indeed a coordinate of modulus
at least $1/2$ suffices by monotonicity, and otherwise the sum is at
least $(1/2-1/96)s$. The six single letters now give $1-\phi\ge1-q_*$.
Everywhere $1+\phi\ge2/Z\ge1-q_*$. Integrating the Gaussian
$\exp(-na_*s)$ and bounding the other frequencies by $q_*^{2n}$
as before gives the uniform remainder after $N_*$ steps
\begin{equation}\label{arith:secondtail}
 \frac{2}{3\cdot31N_*(12a_*)^{3/2}}+
 \frac{q_*^{2N_*+2}}{(N_*+1)(1-q_*^2)}.
\end{equation}
Here we used $\sqrt{1000}\ge31$ and $\pi\ge3$.

Use the same interval rules with $U_*=2^{51}$ in place of $U$,
now taking one plus the integer square-root floor for the upper
square-root numerator. Use successive multiplications for powers.
Enclose $y,p,r,r_c$ first. Build the unnormalized octant weights
by raising $y$ to $j$ and scaling by the integer sign and multinomial
multiplicity. Sum for $Z$ and use its interval reciprocal for
normalization. Form $a_*$ before normalization by taking the maximum
of the two unnormalized fourth moments (including the factor three)
and subtracting one forty-eighth of this maximum from the unnormalized
second moment, then multiply by $1/Z$. For $q_*$ scale $y(1/Z)$ by
$47/192$ before subtraction. In \eqref{arith:secondtail} use
$(12a_*)\sqrt{12a_*}$, taking the reciprocal after forming each full
denominator. The upper endpoint is $2691491584/U_*$.

To bound $G_\tau(x)$ from above for $|x_i|\le24$, proceed as follows.
\begin{enumerate}
\item Condition on the number of first-axis letters, with masses
$h_{nk}$ of $\mathrm{Bin}(n,1/3)$. The other two counts split fairly.
Conditioning also on one additional difference step gives
\[
 u_n(0)=\sum_{k=0}^n h_{nk}^2 b_{n-k},
 \qquad u_n(1)=\frac{3u_{n+1}(0)-u_n(0)}2.
\]
Use $h_{n+1,k}=(2h_{nk}+h_{n,k-1})/3$ through $n+1=N_*+1$,
intersect the resulting $u$ intervals with $[0,1]$, and set
$u_0(1)=0$.
\item Starting from $\cos(\pi/5)=(1+\sqrt5)/4$, take three positive
half angles for $c_*=\cos(2\pi/80)$ and set
$s_*=\sqrt{1-c_*^2}$. Generate the first quadrant by successive
rotations $(x,z)\mapsto(xc_*-zs_*,zc_*+xs_*)$
from $(1,0)$. Intersect each stored cosine with $[0,1]$, fixing the
last at zero, and reflect to complete the grid.
\item On sorted frequencies in $\{0,\ldots,40\}^3$ multiply each
unnormalized weight by its three cosines in coordinate order,
sum and multiply by $1/Z$. Intersect $\phi$ with $[-1,1]$ and
$\phi\phi$ with $[0,1]$, fixing the latter at one for zero frequency.
Use the same descending polynomial evaluation as above, now through
$N_*$ and omitting $\widehat v$. Expand permutations and invert one
coordinate at a time in reverse order. For each output coordinate
$0,\ldots,24$, multiply by the cosine times its frequency multiplicity
(one at $0,40$, two otherwise), sum and divide by $80$ in each pass.
Add the upper endpoint of \eqref{arith:secondtail} to the resulting
upper endpoints, using reflections for negative coordinates. Denote
these bounds by $\overline G_\tau(x)$.
\end{enumerate}

For each $a,b,\tau$ construct $\overline Q_\tau(a,b)$ by summing
upper endpoints over the corresponding count records. In each record
compute
\[
  (1/r)^{\nu-E_\tau}\big(1/(r_cp)\big)^{E_\tau}-1
\]
using interval reciprocals and powers. Multiply by $y$ successively
$\ell$ times, then by the reciprocal of $Z^2$, then by
$m(1+\tau)$, and divide by three. This encloses the corresponding
coefficient of $F_\tau(b)$ in \eqref{arith:row}. For $a,a'\in\mathcal D$ set
\[
 D_{aa'}=\sum_{b\in\mathcal D}\sum_{\tau=0}^1
 \left\lceil
 U_*\overline Q_\tau(a,b)
       \sum_{x\in[a']}\overline G_\tau(x-b)
 \right\rceil .
\]
Thus $D/U_*$ bounds the action of $M$ on nonnegative orbit-constant
functions. In particular the target orbit in this formula is summed
in full. Two intermediate checks are
\[
 U_*\overline G_0(0)=2384325933457034,\qquad
 D_{00}=1818070186632405.
\]
Starting with $d^{(0)}_a=U_*$ for all $a$, repeat
\[
 z_a=\left\lceil (Dd^{(k)})_a/U_*\right\rceil,\qquad
 d^{(k+1)}_a=\max\left\{1,
   \left\lceil U_* z_a/\max_b z_b\right\rceil\right\}.
\]
After $24$ updates $d^{(24)}$ is the integer column $d$ of
Table~\ref{arith:vector}. The final row test gives
\[
 \max_{a\in\mathcal D}
 \frac1{U_*}\left\lceil\frac{(Dd)_a}{d_a}\right\rceil
 =\frac{2210035219807746}{2251799813685248}<0.982 .
\]
Only the inequalities for this positive vector are needed. The two
bounds differ because the periods, cutoffs and roundings differ.

\section*{Verification files}
The supplement \texttt{pei-2026-blue-percolation-six-verification.zip}
contains the witnesses, the verification programs, a table connecting
the checks with the proof and the reference output. It is an archive
of commit \texttt{d003a1fdbeeebd73adacb1d7c0ddc9983b53291d}.
Run \texttt{python3 -B run.py} with a C++17 compiler as described in
the accompanying instructions. The program checks the finite inequalities.
The probabilistic reductions and the estimates for the infinite tails
are proved in the text.

\end{document}